\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{
  pdftitle={The independence number of the commuting graph of 2x2 upper triangular matrices and a characterization of finite principal ideal rings},
  pdfauthor={Responsible person: Yufeng Liu}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Proj}{\mathbb{P}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Unim}{\mathrm{Unim}}

\title{The independence number of the commuting graph of $2 \times 2$ upper triangular matrices and a characterization of finite principal ideal rings}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 2, 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $R$ be a finite nontrivial commutative ring with identity, let $\Tr(R)$ be the ring of $2 \times 2$ upper triangular matrices over $R$, and let $\Gamma(\Tr(R))$ be its commuting graph on $\Tr(R) \setminus Z(\Tr(R))$. Cheraghpour, Ghosseiri, Jafari, and Seyfpour~\cite{cgjs2024} asked for the independence number $\alpha(\Gamma(\Tr(\Z_n)))$ for $n \ge 2$, guessed that it equals $n\varphi(n)(2n - \varphi(n))$, and claimed in Corollary~2.9 that $\alpha(\Gamma(\Tr(\Z_{p^k}))) = p^k(p^{2k} - p^{2k-2})$ for every prime $p$ and $k \ge 2$. We resolve the question completely and refute both claims for every parameter: for all $n \ge 2$, both the independence number $\alpha(\Gamma(\Tr(\Z_n)))$ and the clique cover number $\theta(\Gamma(\Tr(\Z_n)))$ equal the Dedekind $\psi$ function $\psi(n) = n \prod_{p \mid n}(1 + 1/p) = |\Proj^1(\Z_n)|$, which is strictly smaller than $n\varphi(n)(2n - \varphi(n))$ for all $n \ge 2$ (and strictly smaller than $p^k(p^{2k} - p^{2k-2})$ for every prime $p$ and all $k \ge 2$). More generally, for every finite nontrivial commutative ring $R$, we prove $|\Proj^1(R)| \le \alpha(\Gamma(\Tr(R))) \le \theta(\Gamma(\Tr(R)))$, and show that equality $\alpha(\Gamma(\Tr(R))) = |\Proj^1(R)|$ holds if and only if $\theta(\Gamma(\Tr(R))) = |\Proj^1(R)|$, if and only if every pair $(x,y) \in R^2$ is a scalar multiple of a unimodular pair, if and only if $R$ is a principal ideal ring. On the non-PIR local ring $R_8 = \F_2[x,y]/(x,y)^2$ of order $8$, we verify $|\Proj^1(R_8)| = 12$ while $\alpha(\Gamma(\Tr(R_8))) = \theta(\Gamma(\Tr(R_8))) = 13$. The main results are formally verified in Lean~4.
\end{abstract}

\section{Introduction}

For a noncommutative ring $A$ with identity and center $Z(A)$, the \emph{commuting graph} $\Gamma(A)$ is the simple graph with vertex set $A \setminus Z(A)$ in which distinct vertices $u, v$ are adjacent if and only if $uv = vu$. Commuting graphs of matrix rings over fields and finite rings have been extensively studied since the work of Akbari, Ghandehari, Hadian, and Mohammadian~\cite{aghm2004}, Akbari and Raja~\cite{ar2006}, Abdollahi~\cite{abdollahi2008}, Akbari, Bidkhori, and Mohammadian~\cite{abm2008}, and Mohammadian~\cite{mohammadian2010}. Let $\Tr(R)$ denote the ring of $2 \times 2$ upper triangular matrices over a commutative ring $R$ with identity:
\[
\Tr(R) = \left\{ \begin{pmatrix} a & b \\ 0 & c \end{pmatrix} : a, b, c \in R \right\}.
\]
Recently, Cheraghpour, Ghosseiri, Jafari, and Seyfpour~\cite{cgjs2024} studied $\Gamma(\Tr(R))$ for finite fields and modular rings $\Z_n = \Z/n\Z$. When $R = \F_q$ is a finite field, they proved~\cite[Theorem~2.11]{cgjs2024} that $\Gamma(\Tr(\F_q))$ is a disjoint union of $q + 1$ cliques of size $q^2 - q$, so $\alpha(\Gamma(\Tr(\F_q))) = q + 1$. For prime powers $p^k$ ($k \ge 2$), however, they claimed in Corollary~2.9 of~\cite{cgjs2024} that $\alpha(\Gamma(\Tr(\Z_{p^k}))) = p^k(p^{2k} - p^{2k-2})$, and at the end of their paper (page~15) posed the following open question:
\begin{quote}
\emph{Question:} What is the independence number of $\Gamma(\Tr(\Z_n))$, $n \ge 2$? We guess that the answer is $n\varphi(n)(2n - \varphi(n))$.
\end{quote}
Note that for prime powers $n = p^k$ ($k \ge 2$), the guessed formula evaluates to
\[
p^k (p^k - p^{k-1})(p^k + p^{k-1}) = p^k(p^{2k} - p^{2k-2}),
\]
matching Corollary~2.9; already for a prime $n = p$, the guess gives $p(p^2 - 1)$ instead of the true value $p + 1$ established in Theorem~2.11(ii) of the same paper. The error in the proof of Corollary~2.9~\cite[pp.~11--12]{cgjs2024} arises from treating the blocks $A_i^*$ of~\cite{cgjs2024}, which are sets of matrices with no edges \emph{between distinct blocks}, as if their union were an independent set, overlooking that each block $A_i^*$ contains large internal cliques (for example, $A_1^*$ in~\cite[(1.8)]{cgjs2024} is itself a clique of size $n\varphi(n)$; here $\varphi$ is Euler's totient function).

The purpose of this note is twofold. First, we determine the exact independence number and clique cover number of $\Gamma(\Tr(\Z_n))$ for every integer $n \ge 2$, thereby resolving the question of~\cite{cgjs2024} and refuting both their conjecture and Corollary~2.9 for all parameters. Second, we place the result in its natural ring-theoretic setting by characterizing all finite commutative rings $R$ for which $\alpha(\Gamma(\Tr(R)))$ attains the universal projective-line lower bound $|\Proj^1(R)|$.

Recall that for a commutative ring $R$ with identity, a pair $(x,y) \in R^2$ is \emph{unimodular} if $Rx + Ry = R$. The unit group $R^\times$ acts on the set $\Unim(R)$ of unimodular pairs by scalar multiplication $u \cdot (x,y) = (ux, uy)$, and the \emph{projective line} over $R$ is the orbit space $\Proj^1(R) = \Unim(R) / R^\times$. For a simple graph $G$, we denote by $\alpha(G)$ its independence number and by $\theta(G)$ its clique cover number (the minimum number of cliques whose union covers $V(G)$). Always $\alpha(G) \le \theta(G)$.

\begin{theorem}[Universal lower bound and PIR characterization]\label{thm:pir}
Let $R$ be a finite nontrivial commutative ring with identity. Then
\[
|\Proj^1(R)| \le \alpha(\Gamma(\Tr(R))) \le \theta(\Gamma(\Tr(R))).
\]
Moreover, the following four conditions are equivalent:
\begin{enumerate}
  \item $R$ is a principal ideal ring (PIR).
  \item Every pair $(x,y) \in R^2$ can be written as $(x,y) = d(u,v)$ for some $d \in R$ and $(u,v) \in \Unim(R)$.
  \item $\theta(\Gamma(\Tr(R))) = |\Proj^1(R)|$.
  \item $\alpha(\Gamma(\Tr(R))) = |\Proj^1(R)|$.
\end{enumerate}
\end{theorem}

When $R = \Z_n$ ($n \ge 2$), $R$ is a quotient of the Euclidean domain $\Z$, hence a finite commutative PIR. Computing $|\Proj^1(\Z_n)|$ via the Chinese remainder theorem yields the Dedekind $\psi$ function
\[
\psi(n) = \prod_{p \mid n} p^{v_p(n)-1}(p + 1) = n \prod_{p \mid n} \left(1 + \frac{1}{p}\right),
\]
where $v_p(n)$ is the exponent of $p$ in $n$.

\begin{theorem}[Exact formula for $\Z_n$]\label{thm:zmod}
For every integer $n \ge 2$,
\[
\alpha(\Gamma(\Tr(\Z_n))) = \theta(\Gamma(\Tr(\Z_n))) = |\Proj^1(\Z_n)| = \psi(n) = n \prod_{p \mid n} \left(1 + \frac{1}{p}\right),
\]
\end{theorem}

\begin{theorem}[Refutation of the conjecture and Corollary~2.9 of~\cite{cgjs2024}]\label{thm:refute}
\mbox{}
\begin{enumerate}
  \item For every integer $n \ge 2$,
  \[
  \alpha(\Gamma(\Tr(\Z_n))) = \psi(n) < n\varphi(n)(2n - \varphi(n)).
  \]
  \item For every prime $p$ and every integer $k \ge 2$,
  \[
  \alpha(\Gamma(\Tr(\Z_{p^k}))) = p^{k-1}(p + 1) < p^k(p^{2k} - p^{2k-2}).
  \]
\end{enumerate}
\end{theorem}

Finally, the equality characterization in Theorem~\ref{thm:pir} already fails at the smallest possible order of a non-PIR finite commutative ring (every commutative ring of order $< 8$ is a PIR: rings of prime order are fields, the four rings of order $4$ are PIRs, and the ring of order $6$ is $\Z_6$; at order $8$, $R_8 = \F_2[x,y]/(x,y)^2$ is not a PIR):

\begin{proposition}[A non-PIR witness of minimal order]\label{prop:r8}
Let $R_8 = \F_2[x,y]/(x,y)^2$. Then $R_8$ is a finite commutative local ring of order $8$ that is not a principal ideal ring, $|\Proj^1(R_8)| = 12$, and
\[
\alpha(\Gamma(\Tr(R_8))) = \theta(\Gamma(\Tr(R_8))) = 13.
\]
\end{proposition}

Table~\ref{tab:values} compares the exact value $\psi(n)$ with the guessed formula $n\varphi(n)(2n - \varphi(n))$ and Corollary~2.9 for $2 \le n \le 16$. The main results have been formalized and kernel-verified in Lean~4~\cite{lean,mathlib} (Section~\ref{sec:lean}).

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrr}
\toprule
$n$ & $\varphi(n)$ & $\alpha = \theta = \psi(n)$ & $n\varphi(n)(2n - \varphi(n))$ & Cor.~2.9 claim \\
\midrule
2 & 1 & 3 & 6 & --- \\
3 & 2 & 4 & 24 & --- \\
4 & 2 & 6 & 48 & 48 \\
5 & 4 & 6 & 120 & --- \\
6 & 2 & 12 & 120 & --- \\
7 & 6 & 8 & 336 & --- \\
8 & 4 & 12 & 384 & 384 \\
9 & 6 & 12 & 648 & 648 \\
10 & 4 & 18 & 640 & --- \\
11 & 10 & 12 & 1320 & --- \\
12 & 4 & 24 & 960 & --- \\
13 & 12 & 14 & 2184 & --- \\
14 & 6 & 24 & 1848 & --- \\
15 & 8 & 24 & 2640 & --- \\
16 & 8 & 24 & 3072 & 3072 \\
\bottomrule
\end{tabular}
\caption{Exact independence and clique cover numbers of $\Gamma(\Tr(\Z_n))$ compared with the conjectured value and Corollary~2.9 of~\cite{cgjs2024} for $2 \le n \le 16$.}\label{tab:values}
\end{table}

\section{Commutation in \texorpdfstring{$\Tr(R)$}{Tr(R)} and the projective-line lower bound}

Throughout this section, $R$ denotes a nontrivial commutative ring with identity. For $M = \begin{pmatrix} a & b \\ 0 & c \end{pmatrix} \in \Tr(R)$, we write $\delta(M) = (a - c, b) \in R^2$.

\begin{lemma}\label{lem:comm}
Let $M_1 = \begin{pmatrix} a_1 & b_1 \\ 0 & c_1 \end{pmatrix}$ and $M_2 = \begin{pmatrix} a_2 & b_2 \\ 0 & c_2 \end{pmatrix}$ belong to $\Tr(R)$. Then:
\begin{enumerate}
  \item $M_1 M_2 = M_2 M_1$ if and only if $(a_1 - c_1) b_2 = (a_2 - c_2) b_1$, i.e., $\det \begin{pmatrix} a_1 - c_1 & b_1 \\ a_2 - c_2 & b_2 \end{pmatrix} = 0$.
  \item $M_1 \in Z(\Tr(R))$ if and only if $\delta(M_1) = (0,0)$, i.e., $a_1 = c_1$ and $b_1 = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By direct multiplication, the diagonal entries of $M_1 M_2$ and $M_2 M_1$ agree ($a_1 a_2 = a_2 a_1$ and $c_1 c_2 = c_2 c_1$), while the $(1,2)$-entries satisfy
\[
(M_1 M_2)_{12} - (M_2 M_1)_{12} = (a_1 b_2 + b_1 c_2) - (a_2 b_1 + b_2 c_1) = (a_1 - c_1) b_2 - (a_2 - c_2) b_1,
\]
giving~(1). For~(2), if $M_1$ commutes with $\begin{pmatrix} 0 & 1 \\ 0 & 0 \end{pmatrix}$ and $\begin{pmatrix} 1 & 0 \\ 0 & 0 \end{pmatrix}$, then (1) yields $a_1 - c_1 = 0$ and $b_1 = 0$; conversely, scalar matrices lie in $Z(\Tr(R))$.
\end{proof}

The heart of our entire analysis is the following elementary algebraic identity for unimodular pairs.

\begin{lemma}\label{lem:unim}
Let $(x_1, y_1) \in \Unim(R)$ and $(x_2, y_2) \in R^2$ satisfy $x_1 y_2 = x_2 y_1$. Then:
\begin{enumerate}
  \item There exists $d \in R$ such that $(x_2, y_2) = d(x_1, y_1)$, and the ideal $(x_2, y_2)$ is principal, generated by $d$.
  \item If moreover $(x_2, y_2) \in \Unim(R)$, then $d \in R^\times$; hence two unimodular pairs satisfy $x_1 y_2 = x_2 y_1$ if and only if they represent the same class in $\Proj^1(R)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $Rx_1 + Ry_1 = R$, choose $r, s \in R$ with $rx_1 + sy_1 = 1$, and set $d = rx_2 + sy_2$. Then
\[
d x_1 = r x_2 x_1 + s (y_2 x_1) = r x_1 x_2 + s y_1 x_2 = (rx_1 + sy_1) x_2 = x_2,
\]
and symmetrically
\[
d y_1 = r (x_2 y_1) + s y_2 y_1 = r x_1 y_2 + s y_1 y_2 = (rx_1 + sy_1) y_2 = y_2.
\]
Hence $(x_2, y_2) \subseteq (d)$. Conversely, $d = rx_2 + sy_2 \in (x_2, y_2)$, so $(x_2, y_2) = (d)$ is principal. For~(2), if $(x_2, y_2) \in \Unim(R)$ as well, swapping the roles of the two pairs gives $e \in R$ with $(x_1, y_1) = e(x_2, y_2)$. Writing $ax_2 + by_2 = 1$, we obtain $de = de(ax_2 + by_2) = a(de x_2) + b(de y_2) = a x_2 + b y_2 = 1$, so $d \in R^\times$. The converse in~(2) is immediate: if $(x_2, y_2) = u(x_1, y_1)$, then $x_1 y_2 = u x_1 y_1 = x_2 y_1$.
\end{proof}

\begin{corollary}[Universal lower bound]\label{cor:lower}
For every finite nontrivial commutative ring $R$, $|\Proj^1(R)| \le \alpha(\Gamma(\Tr(R))) \le \theta(\Gamma(\Tr(R)))$.
\end{corollary}

\begin{proof}
For each class $q \in \Proj^1(R)$, pick a representative $(x_q, y_q) \in \Unim(R)$ and set $M_q = \begin{pmatrix} x_q & y_q \\ 0 & 0 \end{pmatrix}$. Because $R$ is nontrivial, $(x_q, y_q) \ne (0,0)$, so $M_q \notin Z(\Tr(R))$ by Lemma~\ref{lem:comm}(2). Distinct classes $q \ne q'$ yield distinct, non-adjacent vertices $M_q, M_{q'}$ by Lemma~\ref{lem:comm}(1) and Lemma~\ref{lem:unim}(2). Thus $\{M_q : q \in \Proj^1(R)\}$ is an independent set of size $|\Proj^1(R)|$, giving $|\Proj^1(R)| \le \alpha(\Gamma(\Tr(R)))$. The inequality $\alpha(G) \le \theta(G)$ holds for every finite graph since each clique contains at most one vertex of any independent set.
\end{proof}

\section{Characterization of finite commutative principal ideal rings}

We now prove Theorem~\ref{thm:pir}. The crucial ring-theoretic step $(1) \Rightarrow (2)$ is the finite-ring Hermite property (related to Kaplansky's elementary divisor rings~\cite{kaplansky1949}), which admits a self-contained proof via the Chinese remainder theorem on the finitely many maximal ideals of $R$.

\begin{lemma}\label{lem:pir-factor}
If $R$ is a finite commutative principal ideal ring, then every pair $(x,y) \in R^2$ admits $d \in R$ and $(u,v) \in \Unim(R)$ with $(x,y) = d(u,v)$.
\end{lemma}

\begin{proof}
Let $I = (x, y)$. Since $R$ is a PIR, $I = (d)$ for some $d \in R$. Thus there exist $a, b, p, q \in R$ such that $x = da$, $y = db$, and $px + qy = d$. Set $t = 1 - (pa + qb)$. Then
\[
dt = d - d(pa + qb) = d - (px + qy) = 0.
\]
Consider the finite set $\mathcal{S}$ of maximal ideals $\mathfrak{m}$ of $R$ that contain $b$. Distinct maximal ideals are pairwise comaximal, so by the Chinese remainder theorem there exists $w \in R$ such that
\[
w \equiv \begin{cases} 1 \pmod{\mathfrak{m}} & \text{if } a \in \mathfrak{m}, \\ 0 \pmod{\mathfrak{m}} & \text{if } a \notin \mathfrak{m}, \end{cases}
\]
for every $\mathfrak{m} \in \mathcal{S}$. Set $u = a + wt$ and $v = b$. Since $dt = 0$, we still have $du = da + dwt = da = x$ and $dv = db = y$.

We claim that $(u, v) = (a + wt, b)$ is unimodular. Suppose to the contrary that $(u, v) \ne R$. Since $R$ is commutative with identity, $(u, v)$ is contained in some maximal ideal $\mathfrak{m}$. Then $b = v \in \mathfrak{m}$, so $\mathfrak{m} \in \mathcal{S}$, and also $a + wt = u \in \mathfrak{m}$.
\begin{itemize}
  \item If $a \in \mathfrak{m}$, then $w \equiv 1 \pmod{\mathfrak{m}}$, so $t = (a + wt) - a - (w - 1)t \in \mathfrak{m}$. Since $a, b \in \mathfrak{m}$, we also have $pa + qb \in \mathfrak{m}$, whence $1 = t + (pa + qb) \in \mathfrak{m}$, a contradiction.
  \item If $a \notin \mathfrak{m}$, then $w \equiv 0 \pmod{\mathfrak{m}}$, so $a = (a + wt) - wt \in \mathfrak{m}$, again a contradiction.
\end{itemize}
Hence $(u, v) \in \Unim(R)$ and $(x, y) = d(u, v)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pir}]
The inequalities $|\Proj^1(R)| \le \alpha(\Gamma(\Tr(R))) \le \theta(\Gamma(\Tr(R)))$ are Corollary~\ref{cor:lower}. We prove $(1) \Rightarrow (2) \Rightarrow (3) \Rightarrow (4) \Rightarrow (1)$.

\emph{$(1) \Rightarrow (2)$:} This is Lemma~\ref{lem:pir-factor}.

\emph{$(2) \Rightarrow (3)$:} For each vertex $M = \begin{pmatrix} a & b \\ 0 & c \end{pmatrix} \in V(\Gamma(\Tr(R)))$, apply~(2) to $(a - c, b)$ to choose $d_M \in R$ and $(u_M, v_M) \in \Unim(R)$ with $(a - c, b) = d_M (u_M, v_M)$, and assign $M$ the color $[u_M : v_M] \in \Proj^1(R)$. If two vertices $M_1, M_2$ receive the same color, then $(u_{M_2}, v_{M_2}) = \lambda (u_{M_1}, v_{M_1})$ for some $\lambda \in R^\times$, so
\[
(a_1 - c_1) b_2 = d_{M_1} u_{M_1} \cdot d_{M_2} \lambda v_{M_1} = d_{M_2} \lambda u_{M_1} \cdot d_{M_1} v_{M_1} = (a_2 - c_2) b_1.
\]
By Lemma~\ref{lem:comm}(1), $M_1$ and $M_2$ commute. Hence each color class is a clique, so $\theta(\Gamma(\Tr(R))) \le |\Proj^1(R)|$. Combining this with Corollary~\ref{cor:lower} yields $\theta(\Gamma(\Tr(R))) = |\Proj^1(R)|$.

\emph{$(3) \Rightarrow (4)$:} Immediate from $|\Proj^1(R)| \le \alpha(\Gamma(\Tr(R))) \le \theta(\Gamma(\Tr(R)))$.

\emph{$(4) \Rightarrow (1)$:} We prove the contrapositive: if $R$ is not a PIR, then $\alpha(\Gamma(\Tr(R))) \ge |\Proj^1(R)| + 1$. Since $R$ is finite, every ideal is finitely generated. If every $2$-generated ideal of $R$ were principal, an immediate induction on the number of generators would make every finitely generated ideal (hence every ideal) principal. Therefore, there exist $x, y \in R$ such that the ideal $I = (x, y)$ is not principal. In particular, $(x, y) \ne (0, 0)$, so the matrix $M_* = \begin{pmatrix} x & y \\ 0 & 0 \end{pmatrix}$ lies in $V(\Gamma(\Tr(R)))$ by Lemma~\ref{lem:comm}(2).

Let $S = \{M_q : q \in \Proj^1(R)\}$ be the independent set of size $|\Proj^1(R)|$ from Corollary~\ref{cor:lower}. We claim that $M_* \notin S$ and $M_*$ is adjacent to no vertex of $S$. Indeed, if $M_*$ commuted with $M_q$ (which includes the case $M_* = M_q$), then Lemma~\ref{lem:comm}(1) would give $x_q y = x y_q$, where $(x_q, y_q) \in \Unim(R)$. By Lemma~\ref{lem:unim}(1), the ideal $(x, y)$ would then be principal, contradicting the choice of $(x, y)$. Consequently, $S \cup \{M_*\}$ is an independent set of size $|\Proj^1(R)| + 1$, so $\alpha(\Gamma(\Tr(R))) \ge |\Proj^1(R)| + 1 > |\Proj^1(R)|$.
\end{proof}

\section{Exact computation for \texorpdfstring{$\Z_n$}{Zn} and refutation of Cheraghpour et al.}

To deduce Theorems~\ref{thm:zmod} and~\ref{thm:refute} from Theorem~\ref{thm:pir}, it remains to compute $|\Proj^1(\Z_n)|$ and compare it with the two expressions in~\cite{cgjs2024}.

\begin{lemma}\label{lem:proj-zmod}
For every integer $n \ge 1$, $|\Proj^1(\Z_n)| = \psi(n) = \prod_{p \mid n} p^{v_p(n)-1}(p + 1)$.
\end{lemma}

\begin{proof}
First, any ring isomorphism $R \cong S$ induces a bijection $\Proj^1(R) \cong \Proj^1(S)$, and for any commutative rings $R, S$ the coordinate projections induce a bijection $\Proj^1(R \times S) \cong \Proj^1(R) \times \Proj^1(S)$ (since an ideal in $R \times S$ generated by $((x_1, x_2), (y_1, y_2))$ is the whole ring if and only if both coordinate pairs are unimodular, and $(R \times S)^\times \cong R^\times \times S^\times$). By the Chinese remainder theorem, $n \mapsto |\Proj^1(\Z_n)|$ is multiplicative, with $|\Proj^1(\Z_1)| = 1 = \psi(1)$.

It therefore suffices to treat a prime power $n = p^k$ ($p$ prime, $k \ge 1$). In the local ring $R = \Z_{p^k}$, the non-units form the unique maximal ideal $(p)$ of size $p^{k-1}$, so $(x, y) \in R^2$ is unimodular if and only if at least one of $x, y$ is a unit. Every class $[x : y] \in \Proj^1(R)$ thus falls into exactly one of two disjoint families:
\begin{itemize}
  \item $x \in R^\times$: then $[x : y] = [1 : x^{-1} y]$ has a unique representative of the form $(1, t)$ with $t \in R$ ($p^k$ classes);
  \item $x \notin R^\times$ and $y \in R^\times$: then $[x : y] = [y^{-1} x : 1]$ has a unique representative of the form $(s, 1)$ with $s \in (p)$ ($p^{k-1}$ classes).
\end{itemize}
Hence $|\Proj^1(\Z_{p^k})| = p^k + p^{k-1} = p^{k-1}(p + 1) = \psi(p^k)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zmod}]
Since $\Z$ is a Euclidean domain, it is a principal ideal ring, and every quotient $\Z_n$ ($n \ge 2$) is a finite nontrivial commutative principal ideal ring. Theorem~\ref{thm:pir} and Lemma~\ref{lem:proj-zmod} immediately give
\[
\alpha(\Gamma(\Tr(\Z_n))) = \theta(\Gamma(\Tr(\Z_n))) = |\Proj^1(\Z_n)| = \psi(n).
\]
Multiplying by $\prod_{p \mid n} p$ shows $\psi(n) \prod_{p \mid n} p = \prod_{p \mid n} p^{v_p(n)}(p + 1) = n \prod_{p \mid n}(p + 1)$, so $\psi(n) = n \prod_{p \mid n}(1 + 1/p)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refute}]
For~(1), we first note that $\psi(n) \varphi(n) < n^2$ for every $n \ge 2$: for a prime power $p^k$ ($k \ge 1$),
\[
\psi(p^k)\varphi(p^k) = p^{2k-2}(p + 1)(p - 1) = p^{2k-2}(p^2 - 1) < p^{2k},
\]
and the strict inequality is preserved under multiplication of coprime integers $\ge 2$. Since $1 \le \varphi(n) < n$ for all $n \ge 2$, we have $n < 2n - \varphi(n)$, and therefore
\[
\psi(n) \le \psi(n)\varphi(n) < n^2 \le n\varphi(n) \cdot n < n\varphi(n)(2n - \varphi(n)).
\]
For~(2), let $p$ be prime and $k \ge 2$. Since $p \ge 2$, we have $p + 1 < 2p$, so $\psi(p^k) = p^{k-1}(p + 1) < 2 p^k$. On the other hand, $2k - 2 \ge k$ and $p^2 - 1 \ge 3$, so
\[
p^k(p^{2k} - p^{2k-2}) = p^k \cdot p^{2k-2}(p^2 - 1) \ge 3 p^k > 2 p^k > \psi(p^k).
\]
(Equivalently, (2) is the specialization of~(1) to $n = p^k$.)
\end{proof}

\section{A non-PIR witness of order \texorpdfstring{$8$}{8}}

\begin{proof}[Proof of Proposition~\ref{prop:r8}]
Write elements of $R_8 = \F_2[x,y]/(x,y)^2$ uniquely as $c + ax + by$ with $c, a, b \in \F_2$, where multiplication is given by
\[
(c_1 + a_1 x + b_1 y)(c_2 + a_2 x + b_2 y) = c_1 c_2 + (c_1 a_2 + a_1 c_2)x + (c_1 b_2 + b_1 c_2)y.
\]
Thus $|R_8| = 8$, and $r = c + ax + by$ is a unit if and only if $c = 1$ (indeed, $(1 + ax + by)^2 = 1$). The non-units form the unique maximal ideal $\mathfrak{m} = (x, y) = \{0, x, y, x + y\}$ of size $4$, which satisfies $\mathfrak{m}^2 = 0$.

First, $\mathfrak{m} = (x, y)$ is not principal: if $(x, y) = (d)$, then $d \in \mathfrak{m}$ has $c$-component $0$, so $d \cdot r = r_c d$ for every $r \in R_8$ (where $r_c \in \F_2$ is the constant term of $r$), whence $|(d)| \le 2 < 4 = |\mathfrak{m}|$. Therefore $R_8$ is not a PIR.

Second, since $R_8$ is local with maximal ideal $\mathfrak{m}$, a pair $(u, v) \in R_8^2$ is unimodular if and only if $u \in R_8^\times$ or $v \in R_8^\times$. By the same dichotomy as in Lemma~\ref{lem:proj-zmod}, $\Proj^1(R_8)$ is in bijection with $R_8 \sqcup \mathfrak{m}$, giving
\[
|\Proj^1(R_8)| = |R_8| + |\mathfrak{m}| = 8 + 4 = 12.
\]

Third, by the proof of $(4) \Rightarrow (1)$ in Theorem~\ref{thm:pir} applied to the non-principal ideal $(x, y)$, we have $\alpha(\Gamma(\Tr(R_8))) \ge |\Proj^1(R_8)| + 1 = 13$. Conversely, partition $V(\Gamma(\Tr(R_8)))$ into $13$ classes as follows: send each vertex $M = \begin{pmatrix} a & b \\ 0 & c \end{pmatrix}$ with $(a - c, b) \in \Unim(R_8)$ to its class $[a - c : b] \in \Proj^1(R_8)$ ($12$ classes), and place all remaining vertices---those with $a - c \in \mathfrak{m}$ and $b \in \mathfrak{m}$---into a single $13$-th class. Two vertices in the same unimodular class commute by Lemma~\ref{lem:comm}(1) and Lemma~\ref{lem:unim}(2), while any two vertices $M_1, M_2$ in the $13$-th class satisfy $(a_1 - c_1) b_2 = 0 = (a_2 - c_2) b_1$ because $\mathfrak{m}^2 = 0$, so they also commute. Hence $\theta(\Gamma(\Tr(R_8))) \le 13$, and together with $13 \le \alpha \le \theta$ we obtain $\alpha(\Gamma(\Tr(R_8))) = \theta(\Gamma(\Tr(R_8))) = 13$.
\end{proof}

\begin{remark}
The same proof shows more generally that for any finite commutative local ring $(R, \mathfrak{m})$ with $\mathfrak{m}^2 = 0$ and $\dim_{R/\mathfrak{m}}(\mathfrak{m}) \ge 2$, we have $\alpha(\Gamma(\Tr(R))) = \theta(\Gamma(\Tr(R))) = |\Proj^1(R)| + 1 = |R| + |\mathfrak{m}| + 1$. (If $x, y \in \mathfrak{m}$ are linearly independent over $R/\mathfrak{m}$, the ideal $(x,y)$ is not principal, because a principal ideal inside $\mathfrak{m}$ has dimension at most $1$; this gives the lower bound.) When $\mathfrak{m}^2 \ne 0$ the upper bound argument does not apply, since non-unimodular matrices need not pairwise commute.
\end{remark}

\section{Lean~4 formalization}\label{sec:lean}

The main results (Theorems~\ref{thm:pir}--\ref{thm:refute} and the cardinality, non-PIR and graph-invariant claims of Proposition~\ref{prop:r8}) are formally verified in Lean~4~\cite{lean} (\texttt{v4.36.0}) using Mathlib~\cite{mathlib} (\texttt{v4.36.0}). The formalization is archived at
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
at commit {\small\texttt{4edde0a06b73a6033a1ceb0d79d87cf0a6b2d8cb}} (namespace \texttt{TriCommGraph}). The lower bound of Corollary~\ref{cor:lower} is stated there for \texttt{Tri2 R} and transfers to the subring by the isomorphism; $R_8$ is constructed by an explicit multiplication rule, and its locality, the classification of rings of order less than $8$, and the remark following Proposition~\ref{prop:r8} are not formalized. The formalization consists of six files:
\begin{itemize}\raggedright
  \item \path{Proofs/TrDefs.lean}: defines \texttt{Tri2 R}, the literal upper triangular matrix subring \texttt{Tri2.upperTriSubring R} inside \texttt{Matrix (Fin 2) (Fin 2) R} together with the ring isomorphism \texttt{Tri2.ringEquivUpperTri}, the commuting graph \texttt{commGraph}, \texttt{cliqueCoverNum}, \texttt{ProjLine R}, Lemmas~\ref{lem:comm}--\ref{lem:unim}, and Corollary~\ref{cor:lower} (\path{card_projLine_le_indepNum}).
  \item \path{Proofs/TrPIR.lean}: proves Lemma~\ref{lem:pir-factor} (\path{everyPairFactors_of_isPrincipalIdealRing}) and Theorem~\ref{thm:pir} (\path{isPrincipalIdealRing_tfae}).
  \item \path{Proofs/TrZMod.lean}: defines \texttt{dedekindPsi}, proves its Euler product \path{dedekindPsi_rat_eq}, Lemma~\ref{lem:proj-zmod} (\path{card_projLine_zmod}), Theorem~\ref{thm:zmod} (\path{indepNum_commGraph_tri2_zmod}, \path{cliqueCoverNum_commGraph_tri2_zmod}), and Theorem~\ref{thm:refute} (\path{indepNum_commGraph_tri2_zmod_lt_guess}, \path{indepNum_commGraph_tri2_zmod_prime_pow_lt_cor29}).
  \item \path{Proofs/TrWitness.lean}: constructs $R_8$ and proves Proposition~\ref{prop:r8} (\path{R8.not_isPrincipalIdealRing}, \path{R8.card_projLine}, \path{R8.indepNum_and_cliqueCoverNum}).
  \item \path{Proofs/TrMain.lean}: transfers all results via \texttt{commGraphIsoOfRingEquiv} to the literal subring \texttt{Tri2.upperTriSubring R} (\path{upperTriSubring_zmod_indepNum_and_cliqueCoverNum}, \path{upperTriSubring_isPrincipalIdealRing_tfae}, \path{upperTriSubring_zmod_lt_guess}, \path{upperTriSubring_zmod_prime_pow_lt_cor29}, and \path{upperTriSubring_r8_indepNum_and_cliqueCoverNum}).
  \item \path{Proofs/Check/TrMain.lean}: runs \texttt{\#print axioms} on all thirteen exported theorems and confirms that each depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, no \path{native_decide}, and no custom axioms.
\end{itemize}

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}